\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,mathpazo}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[left=29mm,right=29mm,top=25mm,bottom=25mm]{geometry}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\Xw}{\mathfrak X}
\newcommand{\Lop}{\mathcal L}
\newcommand{\Kop}{\mathcal K}
\newcommand{\Cal}{\operatorname{Cal}}
\newcommand{\F}{\mathbb F}
\newcommand{\doi}[1]{\url{https://doi.org/#1}}
\hypersetup{pdftitle={Finite-dimensional Calkin algebras and prescribed reflexivity defects},pdflang={en},pdfauthor={Daniel Kmita and Carlos Lizama},pdfkeywords={Calkin algebra, operator reflexivity, quasi-reflexivity, compact approximation}}
\begin{document}
\begin{center}
{\LARGE\bfseries Finite-dimensional Calkin algebras and prescribed reflexivity defects\par}
\vspace{7pt}
{\large Daniel Kmita\textsuperscript{1} and Carlos Lizama\textsuperscript{2}\par}
\vspace{5pt}
{\small
\textsuperscript{1}Departamento de Matem\'atica, Universidade Federal de Santa Catarina, Florian\'opolis, Brazil\\
\href{mailto:danieljkm77@gmail.com}{danieljkm77@gmail.com}\\[2pt]
\textsuperscript{2}Departamento de Matem\'atica y Ciencia de la Computaci\'on, Universidad de Santiago de Chile, Santiago, Chile\\
Corresponding author: \href{mailto:carlos.lizama@usach.cl}{carlos.lizama@usach.cl}\par}
\end{center}

\begin{abstract}
Let $A$ be a finite-dimensional unital Banach algebra over the real or complex field with norm-one identity, and let $J$ be a two-sided ideal of $A$. We construct a separable infinite-dimensional reflexive Banach space $Y$ whose Calkin algebra is isometrically isomorphic to $A$ and whose Calkin quotient admits a unital multiplicative isometric section. Under this identification, the image in the quotient of the canonical copy of $\mathcal K(Y)^{**}$ inside $\mathcal L(Y)$ is exactly $J$. Consequently, both $\mathcal K(Y)$ and $\mathcal L(Y)$ are quasi-reflexive of order $\dim J$. In particular, every such algebra occurs as the Calkin algebra of a space with reflexive full operator space, and every finite quasi-reflexive order occurs for a full operator space. The proof extends the Wang--Zhu operator theorem to subspaces of finite powers, extracts uniform finite cubes from their construction, and combines finite-dimensional invariant-subspace constraints with explicit tensors annihilating compact operators.
\end{abstract}

{\small\noindent\textbf{Acknowledgments.} Daniel Kmita was financed in part by the Coordena\c c\~ao de Aperfei\c coamento
de Pessoal de N\'ivel Superior -- Brasil (CAPES) -- Finance Code 001.
Carlos Lizama acknowledges support from the Agencia Nacional de Investigaci\'on y Desarrollo (ANID), Chile, through Fondo Nacional de Desarrollo Cient\'ifico y Tecnol\'ogico (FONDECYT) grant 1260057.\par}

\section{Introduction}

For a Banach space $Y$, let $\Lop(Y)$ denote the bounded operators,
$\Kop(Y)$ the compact operators and
$\Cal(Y)=\Lop(Y)/\Kop(Y)$ the Calkin algebra. Finite-dimensional
Calkin algebras describe operator spaces in which every operator
is a compact perturbation of one of finitely many prescribed
directions. We study how this quotient algebra can coexist with
reflexivity, or a specified finite defect of reflexivity, of the
entire space $\Lop(Y)$.

Wang and Zhu \cite{WZ2026} construct a reflexive real space $\Xw$
with a bimonotone Schauder basis such that every operator from a
closed infinite-dimensional subspace into $\Xw$ is a scalar multiple
of the inclusion plus a compact operator. We use the detailed
estimates of their construction to pass from single inputs to
finite tuples. We also extract uniform finite cubes from its block
subspaces. These two consequences permit finite-dimensional algebra
data and compact-approximation obstructions to be imposed in the
same reflexive ambient space.

Finite-dimensional Calkin algebras already occur in earlier work.
Kania and Laustsen \cite{KaniaLaustsen2017} realize an upper
triangular matrix algebra and finite-dimensional semisimple complex
algebras using spaces arising from the Argyros--Haydon construction.
Liu and Shen \cite{LiuShen2026} also announce arbitrary
finite-dimensional unital Calkin realizations on separable spaces,
as part of an inverse-limit construction.
Motakis and Pelczar-Barwacz \cite{MotakisPelczar2025} construct
infinite-dimensional reflexive Calkin quotients. Their conclusion
concerns reflexivity of the quotient. The recent preprint of Xiang
\cite{Xiang2026} announces an infinite-dimensional real space on
which every bounded operator attains its norm, using in particular
a scalar-plus-compact space with reflexive operator space. The
result below prescribes an arbitrary finite-dimensional quotient
algebra and, simultaneously, the ideal that measures the
reflexivity defect of its full operator space.

All algebras in this paper are associative. The field $\F$ is
$\mathbb R$ or $\mathbb C$. A space $W$ is \emph{quasi-reflexive
of order $m$} if its canonical image in $W^{**}$ has codimension
$m$; order zero means reflexivity. For a separable reflexive $Y$,
there is a canonical isometric embedding
\[
 \Theta_Y:\Kop(Y)^{**}\longrightarrow\Lop(Y)
\]
extending the identity on $\Kop(Y)$. Lemma~\ref{ca:bidual}
constructs this embedding without assuming an approximation property.

\begin{theorem}\label{ca:main}\label{ca:prescribed-ideal}
Let $A$ be a nonzero finite-dimensional unital Banach algebra over
$\F$ with $\|1_A\|=1$, and let $J$ be a two-sided ideal of $A$.
There are a separable infinite-dimensional reflexive Banach space
$Y$, a unital multiplicative linear isometry
$s:A\to\Lop(Y)$ and an isometric algebra isomorphism
$\Phi:A\to\Cal(Y)$ such that
\[
 q_Ys=\Phi,\qquad
 q_Y\Theta_Y\bigl(\Kop(Y)^{**}\bigr)=\Phi(J),
\]
where $q_Y$ is the quotient map. Moreover,
\[
 \dim\bigl(\Kop(Y)^{**}/\Kop(Y)\bigr)
 =\dim\bigl(\Lop(Y)^{**}/\Lop(Y)\bigr)=\dim J.
\]
If $J=A$, the space $Y$ can be chosen with a Schauder basis.
If $J=0$, both $\Kop(Y)$ and $\Lop(Y)$ are reflexive.
\end{theorem}

The ideal in this statement is intrinsic. Proposition
\ref{ca:defect-classification} shows that, whenever $Y$ is
separable and reflexive with finite-dimensional Calkin algebra,
the image $q_Y\Theta_Y(\Kop(Y)^{**})$ is a two-sided ideal and
its dimension equals both displayed defects. Theorem~\ref{ca:main}
realizes every algebra--ideal pair allowed by that condition.
In particular, every nonnegative integer occurs as the
quasi-reflexive order of a full operator space. Over $\mathbb C$
this can be arranged while every operator has a one-point
essential spectrum; see Corollary~\ref{ca:orders}.

The proof has four components. Section~\ref{ca:finite-powers}
extends the Wang--Zhu selection to finitely many input sequences,
showing that operators on subspaces of finite powers are scalar
matrices modulo compact operators. Section~\ref{ca:sec-cubes}
extracts uniform finite cubes by controlling signed interval sums.
Sections~\ref{ca:sec-bidual} and \ref{ca:sec-traces} identify the
canonical bidual range and construct explicit tensors annihilating
compact operators. The realization then encodes left multiplication
on $A$ by coordinate constraints, with the tensors detecting
exactly the quotient $A/J$.

Throughout the construction, $E$ means $\Xw$ over $\mathbb R$
or its specified complexification over $\mathbb C$. Tensor products
with a finite-dimensional coefficient space use the injective
norm, and trace tensors use the projective norm. Quotients by
canonical images in biduals are understood throughout.

\section{Operators on subspaces of finite powers}\label{ca:finite-powers}

Let $\Xw$ be the real space of Wang and Zhu \cite{WZ2026}. Equip
its complexification with
\[
 \|x+\mathrm i y\|_{\mathbb C}
 =\sup_{\theta\in\mathbb R}\|x\cos\theta-y\sin\theta\|.
\]
Interval projections remain contractive. References to numbered
results of \cite{WZ2026} refer throughout to version~1.

\begin{theorem}\label{ca:matrix}
Let $(E,\F)=(\Xw,\mathbb R)$ or
$(\Xw_{\mathbb C},\mathbb C)$. If $k,l\geq1$, $Y\subset E^k$
is closed, and $T:Y\to E^l$ is bounded, then there are
$A\in M_{l,k}(\F)$ and $K\in\Kop(Y,E^l)$ such that
\[
 Ty=(A\otimes I_E)y+Ky\qquad(y\in Y).
\]
In particular, every infinite-dimensional closed complex subspace
of $\Xw_{\mathbb C}$ has the scalar-plus-compact property.
\end{theorem}

The proof requires one coefficient selection controlling all input
coordinates. We establish this extension before passing to operators.

\subsection{Construction data and simultaneous selection}

We retain the data from Sections~2--4 of \cite{WZ2026}.
The chain lengths are $D=\{2^{4j}:j\geq6\}$, with weights
$r_d=d^{-1/4}$. The ordered countable set $\Gamma$ has positions
$\mathsf c_i$ and $\mathsf a_d$. Define the profile and the weight vector by
\[
 \Psi(x)_{\mathsf c_i}=|x(i)|,\quad
 \Psi(x)_{\mathsf a_d}=\rho_d(x),\quad
 R_{\mathsf c_i}=0,\quad R_{\mathsf a_d}=r_d.
\]
Thus $\|x\|=\|\Psi(x)\|_2$ and $\|R\|_1=1/32$.
The maps $P_I$ and $Q_F$ restrict coordinate intervals in
$\mathbb N$ and $\Gamma$, respectively.
A group $G$ of label $h$ has a functional
$g_G=\sum_\gamma\alpha_G(\gamma)b_\gamma$ with rational finite
coefficient vector $\alpha_G$, $\|\alpha_G\|_2\leq1$, and
$|\alpha_G|\leq2c$ for some $c\in C_h$. The sets $C_h$ are the
normalized square-root coefficient sets of \cite[Section~2]{WZ2026},
and the constituent functionals and their admissibility are as in
\cite[Definitions~4.1 and 4.4]{WZ2026}.

The facts we need are the following. The profile is $1$-Lipschitz
and decreases coordinatewise under interval restrictions. Also,
\[
 |g_G(P_Ix)|\leq\langle|\alpha_G|,\Psi(x)\rangle\leq\|x\|,
 \qquad \|\alpha_G\|_\infty\leq2^{-h}.
\]
For $c\in C_h$, $c'\in C_{h'}$, and $h\ne h'$,
$\langle c,c'\rangle\leq2^{-\min(h,h')}$.
A common label in two admissible chains determines their lengths
and all groups preceding that label; labels increase and exceed the
chain length and preceding coordinate supports. These are
\cite[Proposition~2.4, Lemma~4.3 and Proposition~4.5]{WZ2026}.
The numbers $p_h$ and $\delta_h$ are those fixed in
\cite[(2.6)]{WZ2026}; in particular $3/\sqrt{p_h}<2^{-h}$.

\begin{lemma}\label{ca:multi-block}
Let $r\geq1$. Suppose that, for each $i$,
$x_{i,1},\ldots,x_{i,r},y_i\in\Xw$ are supported in a finite
interval $I_i$, with $I_1<I_2<\cdots$. Assume
$\|x_{i,j}\|\leq1$, $\|y_i\|\leq B$, and
\begin{equation}\label{ca:independent-blocks}
 \left\|\sum_{j=1}^r s_jx_{i,j}+ty_i\right\|
 \geq\eta\left(\sum_{j=1}^r s_j^2+t^2\right)^{1/2}
 \quad(s\in\mathbb R^r, t\in\mathbb R)
\end{equation}
for some $B,\eta>0$. There are $b>0$ and $C_r<\infty$ such that,
for every $N\in D$ and every initial segment to be omitted,
there exist finitely supported $a_i\geq0$ beyond that segment,
with $\|a\|_\infty\leq1$, $\sum_i a_i^2=N$, and
\[
 \max_{j\leq r}\left\|\sum_i a_ix_{i,j}\right\|\leq C_r\sqrt N,
 \qquad \left\|\sum_i a_iy_i\right\|\geq2bN^{3/4}.
\]
The constant $b$ is fixed before $N$ and the omitted segment.
\end{lemma}
\begin{proof}
\emph{Separation.}
For $\theta=(s,t)$ on the unit sphere of $\mathbb R^{r+1}$, put
$w_i(\theta)=\sum_js_jx_{i,j}+ty_i$. Norms and profiles are
$(\sqrt r+B)$-Lipschitz in $\theta$. On a countable dense set
containing all coordinate directions extract a subsequence with
\[
 \|w_i(\theta)\|\to\Lambda_\theta,\qquad
 \Psi(w_i(\theta))\to p_\theta\quad\hbox{coordinatewise}.
\]
Fatou's lemma gives
$\|p_\theta-p_{\theta'}\|_2\leq(\sqrt r+B)\|\theta-\theta'\|_2$.
Thus both limits extend continuously to the sphere and the convergences
hold in every direction. By \cite[Lemma~5.1]{WZ2026} and
\eqref{ca:independent-blocks},
\[
 d(\theta)=\bigl(\Lambda_\theta^2-\|p_\theta\|_2^2\bigr)^{1/2}>0.
\]
This continuous function has positive minimum; let $8b=\min d$.
Apply the gliding-hump selection \cite[Lemma~5.3]{WZ2026} to the
countable family of profiles, obtaining successive intervals
$F_i\subset\Gamma$ such that
\[
 \|\Psi(w_i(\theta))-p_\theta-Q_{F_i}\Psi(w_i(\theta))\|_2\to0.
\]
Lipschitz bounds and finite nets make this convergence uniform on the
sphere. After omitting an initial segment,
\begin{equation}\label{ca:profile-separation}
 \|Q_{F_i}\Psi(w_i(\theta))\|_2\geq4b\qquad(\|\theta\|_2=1).
\end{equation}
Hahn--Banach applied to $w_i(s,t)\mapsto4bt$, followed by
\cite[Lemma~7.2]{WZ2026}, gives functionals supported on $I_i$ with
\begin{equation}\label{ca:separating-functionals}
 \phi_i(x_{i,j})=0,\quad\phi_i(y_i)=4b,\quad
 \phi_i=\sum_{\gamma\in F_i}\alpha_i(\gamma)f_{i,\gamma},
 \quad\alpha_i\geq0,\quad\|\alpha_i\|_2\leq1.
\end{equation}
The $f_{i,\gamma}$ belong to the closed absolutely convex hull of
coordinate test functionals on $I_i$; they can be approximated in
norm by admissible rational test functionals on that interval.

\emph{A common probability vector.}
Put $\xi_{i,j}=Q_{F_i}\Psi(x_{i,j})$ and
\[
 d_i=\|\alpha_i\|_2^2+r^{-1}\sum_{j=1}^r\|\xi_{i,j}\|_2^2,\qquad
 \mu_i=d_i^{-1}\left(\alpha_i^2+r^{-1}\sum_{j=1}^r\xi_{i,j}^2\right).
\]
Squares are coordinatewise. We have $16b^2\leq d_i\leq2$, so
these are successive probability vectors and
\begin{equation}\label{ca:probability-domination}
 \alpha_i^2\leq2\mu_i,\qquad \xi_{i,j}^2\leq2r\mu_i.
\end{equation}
The weight $1/r$ keeps the bound for $\alpha_i$ independent of $r$.

Fix a label $h$, write $q=p_h$, and take $0<\epsilon<1/8$.
We use the support-independent finite selection length in
\cite[Lemma~3.1]{WZ2026} and the estimate of
\cite[Proposition~6.2]{WZ2026}. Here is the order of choices,
which ensures compatibility of all inputs.
At stage $m$, choose $n_m$ satisfying (8.4) of \cite{WZ2026}:
$n_m^{-1/2}<\epsilon$ and the stated rapid-growth bounds involving
$q,\delta_h$ and all earlier auxiliary supports. Fix
$L_m=L(n_m,\delta_h,\epsilon^2)$ before thinning. Apply
Proposition~6.2 successively to the $r$ input sequences with
$k=L_m$, $B=1$ and tolerance $\epsilon$.
Each resulting estimate holds for \emph{every} retained subset of
size at most $L_m$ and every coefficient vector of Euclidean norm
at most one. Subsequent thinnings preserve it.
Apply Lemma~3.1 to the first $L_m$ retained probabilities, producing
a common set $A_m$ of size $k_m\geq n_m$ and the auxiliary positive
vectors $u_m,v_m$ of (8.5) in \cite{WZ2026}.
For all $j$ simultaneously,
\[
 z^{(1)}_{m,j}=k_m^{-1/2}\sum_{i\in A_m}x_{i,j},\qquad
 \|z^{(1)}_{m,j}\|\leq3,
\]
\begin{equation}\label{ca:first-selection}
 \Psi(z^{(1)}_{m,j})\leq
 k_m^{-1/2}\sum_{i\in A_m}\xi_{i,j}+4R+\epsilon_{m,j},\qquad
 \epsilon_{m,j}\geq0,\quad\|\epsilon_{m,j}\|_2\leq2\epsilon.
\end{equation}
The profile-limit term divided by $\sqrt{k_m}$ costs at most
$\epsilon$, since its norm is at most one.

Extract coordinatewise limits for all profiles $\Psi(z^{(1)}_{m,j})$
and select common successive intervals $F'_m$ by Lemma~5.3.
Discard finitely many terms so that $\|4Q_{F'_m}R\|_2<\epsilon$.
Restriction of \eqref{ca:first-selection} introduces an error
supported on $F'_m$ of norm at most $3\epsilon$.
Apply Proposition~6.2 successively to these $r$ sequences with
$k=q$, $B=3$, and tolerance $\epsilon$. Choose the same $q$
retained indices $m$, forming a set $H$, and put
\[
 a_i=(qk_m)^{-1/2}\quad(i\in A_m, m\in H),\qquad a_i=0\text{ otherwise}.
\]
Then $\sum_i a_i^2=1$ and, for $z_j=\sum_i a_ix_{i,j}$,
\begin{equation}\label{ca:second-selection}
 \|z_j\|\leq9,\quad
 \Psi(z_j)\leq\sum_i a_i\xi_{i,j}+12R+\Delta_{0,j},\quad
 \|\Delta_{0,j}\|_2\leq4\epsilon+3/\sqrt q.
\end{equation}
The three error terms are the second-selection error $\epsilon$,
the profile limit $3/\sqrt q$, and the normalized sum of errors
on disjoint $F'_m$, bounded by $3\epsilon$.

Write $\nu_m=k_m^{-1}\sum_{i\in A_m}\mu_i$ and
$\nu=q^{-1}\sum_{m\in H}\nu_m=\sum_i a_i^2\mu_i$.
Lemma~3.1 gives $\|u_m\odot v_m-\nu_m\|_1<\epsilon^2$.
The rapid-growth conditions were imposed against every earlier
support, so they survive restriction to $H$.
Consequently the definition of $C_h$ gives
\[
 \omega=q^{-1}\sum_{m\in H}u_m\odot v_m,\qquad
 c=(\omega/\|\omega\|_1)^{1/2}\in C_h,\qquad
 \|\sqrt\nu-c\|_2<\sqrt2\epsilon.
\]
The last inequality follows from
$\|\sqrt v-\sqrt w\|_2^2\leq\|v-w\|_1$ for nonnegative vectors.
Using disjointness of $F_i$ and \eqref{ca:probability-domination},
set $\bar\alpha=\sum_i a_i\alpha_i$ and
$\Delta'=\sqrt2(\sqrt\nu-c)_+$. Then
\[
 \|\bar\alpha\|_2\leq1,\quad
 \bar\alpha\leq\sqrt2c+\Delta',\quad\|\Delta'\|_2\leq2\epsilon,
\]
\begin{equation}\label{ca:multi-profile}
 \Psi(z_j)\leq\sqrt{2r}\,c+12R+\Delta_j,\qquad
 \|\Delta_j\|_2\leq(4+2\sqrt r)\epsilon+3/\sqrt q.
\end{equation}

\emph{A group working for the entire tuple.}
Given $\zeta>0$, choose $\epsilon$ so that the last bound is less
than $2^{-h}$, $2\epsilon<\zeta/2$, and $2B\epsilon<b$.
This is possible since $3/\sqrt{p_h}<2^{-h}$.
Put $\widehat z=\sum_i a_iy_i$ and $\Phi=\sum_i a_i\phi_i$.
Disjoint supports imply $\Phi(z_j)=0$ and $\Phi(\widehat z)=4b$.
Replace $\bar\alpha$ in its representation by
$\beta=\min(\bar\alpha,2c)$. The deleted vector is dominated by
$\Delta'$. The Euclidean norm of constituent evaluations on $z_j$
is at most $(\sum_i a_i^2\|x_{i,j}\|^2)^{1/2}\leq1$ and is at
most $B$ on $\widehat z$. Thus Cauchy--Schwarz bounds the losses
by $2\epsilon$ and $2B\epsilon$.
Approximate $\beta$ from below by rational vectors and approximate
the finitely many test functionals after fixing all $r+1$ vectors.
This gives an admissible nonzero group $G$ of label $h$, supported
in the interval hull of the used $I_i$, such that
\begin{equation}\label{ca:one-group}
 |g_G(z_j)|<\zeta\quad(j\leq r),\qquad
 g_G(\widehat z)>2b,\qquad \|z_j\|\leq9.
\end{equation}
For any group $G'$ of label $h'\ne h$, \eqref{ca:multi-profile}
and the construction data imply
\begin{equation}\label{ca:wrong-label}
 |g_{G'}(P_Iz_j)|\leq D_r2^{-\min(h,h')},\qquad
 D_r=2\sqrt{2r}+12/32+1.
\end{equation}
The terms come from almost orthogonality, the $\ell_\infty$ bound
on $\alpha_{G'}$, and $\|\Delta_j\|_2<2^{-h}$, respectively.

\emph{Chains and the upper bound.}
Starting beyond the prescribed segment, use \eqref{ca:one-group}
$N$ times with $\zeta=1/N$, following the coding for a chain of
length $N$. Obtain successive intervals $J_u$, groups $G_u$,
inputs $z_{u,j}$ and outputs $\widehat z_u$. Each group uses
coefficients of Euclidean norm one, and the coefficient supports
of different groups are disjoint. Choose
$R_0=N<R_1<\cdots<R_N$ so that $\min J_u\geq R_{u-1}$ and
\[
 \left(\sum_{d>R_u,\ d\in D}\rho_d(z_{u,j})^2\right)^{1/2}<1/N
       \quad(j\leq r).
\]
A single cutoff suffices for the finite family of inputs.
Fix $j$ and put $z=\sum_{u=1}^Nz_{u,j}$.
For $d\leq N$ place all indices in a late part; for $d>R_N$
place all in an early part; for $R_{v-1}<d\leq R_v$ split them
as $[1,v)$, $\{v,v+1\}\cap[1,N]$, and $[v+2,N]$.
The early and middle profiles have $\ell_2(D)$ norms at most
$1$ and $\sqrt{162N}$, respectively.

Test the late part with an arbitrary admissible $d$-chain on an
arbitrary interval. Its first meeting group contributes at most
$r_d\|z\|$. Every later label and every late-block label is at
least $\max(d,N)$. By \eqref{ca:wrong-label} unequal labels
contribute at most
$E_{d,N}=D_rN d^{3/4}2^{-\max(d,N)}$.
Equal labels force $d=N$. The largest common label costs at most
$9$ before multiplying by $r_N$. Earlier common groups coincide
with the constructed ones: fully included blocks cost at most
$1/N$ each, and at most two cut blocks cost at most $9$ each.
Their combined cost is at most $28r_N$. Therefore the late
profile at $d$ is at most
\[
 r_d\|z\|+E_{d,N}+28r_N\mathbf1_{\{N\}}(d).
\]
Since $\sum_{d\in D}E_{d,N}^2\leq
D_r^2N^22^{-N}\sum_{d\geq1}d^22^{-d}\leq24D_r^2$, and the
ordinary coordinate part has norm at most $9\sqrt N$,
Minkowski's inequality gives
\[
 \frac{31}{32}\|z\|\leq
 (9+\sqrt{162})\sqrt N+1+\sqrt{24}D_r+28N^{-1/4}.
\]
Thus one may take $C_r=100+6D_r$, simultaneously for all $j$.
The admissible test $r_N\sum_{u=1}^Ng_{G_u}$ evaluates
$\sum_u\widehat z_u$ above $2bN^{3/4}$. Combining the $N$
disjoint coefficient families gives the claimed $a_i$.
\end{proof}

\subsection{Passing from blocks to operators}

\begin{lemma}\label{ca:common-sequence}
Let $V$ be a reflexive real space and let $S_1,\ldots,S_m:V\to\Xw$
be linearly independent modulo compact operators. There are a
bounded weakly null sequence $(v_n)$ in $V$ and $\delta>0$ such that
\[
 \left\|\sum_{j=1}^m s_jS_jv_n\right\|\geq\delta\|s\|_2
       \quad(s\in\mathbb R^m, n\geq1).
\]
\end{lemma}
\begin{proof}
For each unit $s\in\mathbb R^m$, the map $S(s)=\sum_js_jS_j$
is noncompact. Reflexivity gives a bounded weakly null sequence
whose images under $S(s)$ are bounded away from zero: take a
bounded sequence with separated images, extract a weakly convergent
subsequence, and subtract its limit. The lower estimate persists
on a neighborhood of $s$. Compactness of the coefficient sphere
gives finitely many such neighborhoods $U_h$, corresponding
sequences $(v_{n,h})$, and a common positive bound $2\delta$.
Extract so that all $S_jv_{n,h}$ are approximated with errors tending
to zero by blocks on intervals $I_{n,h}$, successive in lexicographic
order of $(n,h)$. Then $v_n=\sum_hv_{n,h}$ is bounded and weakly
null, and, uniformly on the coefficient sphere,
\[
 \|P_{I_{n,h}}S(s)v_n-S(s)v_{n,h}\|\to0.
\]
For each $s$ choose $h$ with $s\in U_h$ and use contractivity of
the interval projection. Omit an initial segment and use homogeneity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ca:matrix}]
Over the reals it suffices to take $l=1$ and an infinite-dimensional
$Y$. In the finite-dimensional case all maps are compact.
Let $\pi_j:Y\to\Xw$ be the restricted coordinate maps and use
the maximum norm on the product. Reorder the coordinates so that
$[\pi_1],\ldots,[\pi_r]$ form a basis of their span modulo compacts.
Here $r\geq1$, since otherwise the inclusion of $Y$ in $\Xw^k$
would be compact. If $[T]$ is outside this span, apply
Lemma~\ref{ca:common-sequence} to $\pi_1,\ldots,\pi_r,T$ and
scale to obtain $v_i\in B_Y$ with uniformly independent images.
For $j>r$ write
$\pi_j=\sum_{u\leq r}c_{ju}\pi_u+K_j$, with $K_j$ compact.
Extract so that $\sum_i\|K_jv_i\|<\infty$ for every such $j$.
Approximate the remaining $r+1$ image sequences by common successive
blocks with summable errors small enough to preserve half their
independence constant. Lemma~\ref{ca:multi-block} gives, for
$u_N=\sum_i a_iv_i$,
\[
 \max_{j\leq r}\|\pi_ju_N\|\leq C_r\sqrt N+O(1),\qquad
 \|Tu_N\|\geq2bN^{3/4}-O(1).
\]
The error constants are independent of $N$, since $|a_i|\leq1$.
All other coordinates are $O(\sqrt N)$ as well. Thus
$\|u_N\|=O(\sqrt N)$ contradicts boundedness of $T$.

For the complex case regard the domain and range as real products
of $2k$ and $2l$ copies of $\Xw$. Let $J_k,J_l$ be their real
matrices for multiplication by $\mathrm i$. The real result gives
$T=A|_Y+K$. Since $Y$ and $T$ are complex,
\[
 T=\tfrac12(T-J_lTJ_k)
   =\tfrac12(A-J_lAJ_k)|_Y+\tfrac12(K-J_lKJ_k).
\]
The first term is a complex scalar matrix and the second is complex
linear and compact. If $k=l=1$ and $T$ takes values in $Y$,
its compact remainder also takes values in the closed subspace $Y$.
\end{proof}

\begin{corollary}\label{ca:dimension-bound}
If $Y\subset E^k$ is closed and infinite-dimensional, then
$\Cal(Y)$ is isomorphic to a unital subalgebra of $M_r(\F)$ for
some $1\leq r\leq k$. Hence $\dim\Cal(Y)\leq k^2$.
\end{corollary}
\begin{proof}
The quotient $V=\Lop(Y,E)/\Kop(Y,E)$ is spanned by restricted
coordinates and has dimension $1\leq r\leq k$.
Right composition gives a faithful antirepresentation of $\Cal(Y)$
on $V$: if every coordinate of $T$ is compact, then $T$ is compact.
Transposing its matrices gives a faithful representation in $M_r(\F)$.
\end{proof}

\section{Uniform cubes in block subspaces}\label{ca:sec-cubes}

We continue with the notation of Section~\ref{ca:finite-powers}.
A block subspace means the closed span of an infinite sequence of
nonzero, finitely supported successive blocks of the basis of $\Xw$.
The constant in the following theorem may depend on the block subspace,
but is independent of the dimension, the initial segment omitted,
and all prescribed gaps.

\begin{theorem}\label{ca:uniform-cubes}
Let $B$ be an infinite-dimensional real block subspace of $\Xw$.
There is $K_B<\infty$ such that, for every $m\geq1$ and $q\geq0$,
there is a real linear map $U:\ell_\infty^m(\mathbb R)\to B$ with
\[
 \|t\|_\infty\leq\|Ut\|\leq K_B\|t\|_\infty,
 \qquad \operatorname{supp}(Ut)\subset(q,\infty),
\]
whose coordinate images are finitely supported successive blocks.
For any sequences of dimensions and nonnegative integers specifying
minimum gaps, such maps can be chosen in successive finite intervals
with at least the prescribed gaps between them.
Every closed infinite-dimensional real subspace of $\Xw$ also contains
$\ell_\infty^m(\mathbb R)$ uniformly in $m$.
The complexifications of these embeddings, with the complexification
norm fixed above, satisfy the same bounds on $\ell_\infty^m(\mathbb C)$.
\end{theorem}

We shall prove the assertion directly from the construction in
\cite{WZ2026}. Recall the explicit profile formula
\begin{equation}\label{ca:chain-profile}
 \|x\|^2=\|x\|_2^2+\sum_{d\in D}\rho_d(x)^2,
 \qquad
 \rho_d(x)=\sup_{I,(G_t)_{t=1}^d}
 \left|r_d\sum_{t=1}^d g_{G_t}(P_Ix)\right|,
\end{equation}
where the supremum is over coordinate intervals and admissible chains.
The notation $\|x\|_2$ on the right denotes the ordinary Euclidean
norm of the coordinate sequence.

Pair consecutive normalized blocks in $B$ as $(x_i,y_i)$, supported
in successive finite intervals $I_i$.
Contractivity of the projection onto the second block gives
$\operatorname{dist}(y_i,\mathbb R x_i)\geq1$.
After passing to a subsequence, \cite[Lemma~7.1 and Corollary~7.3]{WZ2026}
give successive finite intervals $F_i\subset\Gamma$ and $b>0$ such that
\[
 \xi_i=Q_{F_i}\Psi(x_i),\qquad 4b\leq\|\xi_i\|_2\leq1.
\]
We retain the associated separating coefficient vectors $\alpha_i$
and probabilities
$\mu_i=(\alpha_i^2+\xi_i^2)/(\|\alpha_i\|_2^2+\|\xi_i\|_2^2)$,
as in the proof of Lemma~\ref{ca:multi-block} with one input.
In particular, $\xi_i^2\leq2\mu_i$ coordinatewise.
All these data, including $b$, are fixed before any tail or label is chosen.

\begin{lemma}\label{ca:self-group}
There is $\kappa>0$ such that for every label $h$ and every tail of
$(x_i)$ there are finitely supported $u_i\geq0$, with $\sum_i u_i^2=1$,
and an admissible group $G$ of label $h$, supported in the interval
hull of the used $I_i$, for which, writing $z=\sum_i u_ix_i$,
\[
 \|z\|\leq9,\qquad g_G(z)\geq\kappa,\qquad
 |g_{G'}(P_Iz)|\leq5\,2^{-\min(h,h')}\quad(h'\ne h).
\]
The last estimate holds for every interval $I$ and every admissible
group $G'$ of label $h'$.
\end{lemma}
\begin{proof}
Use the two-stage selection of \cite[Lemma~8.1]{WZ2026}, or its
one-input form proved above, with $\epsilon>0$ so small that
$2\epsilon<4b^2$ and $8\epsilon+3/\sqrt{p_h}<2^{-h}$.
It gives $z$, with $\|z\|\leq9$, and $c\in C_h$ such that
\[
 \Psi(z)\leq\sqrt2c+12R+\Delta,\quad \|\Delta\|_2<2^{-h}.
\]
For $\nu=\sum_i u_i^2\mu_i$ and $\beta=\sum_i u_i\xi_i$, the
normalization step of that selection gives
\[
 \beta^2\leq2\nu,\qquad
 \sqrt{2\nu}\leq\sqrt2c+\Delta',\qquad \|\Delta'\|_2\leq2\epsilon.
\]
Because the $F_i$ are disjoint, $16b^2\leq\|\beta\|_2^2\leq1$.
Thus $\widetilde\beta=\min(\beta,2c)$ satisfies
$\|\beta-\widetilde\beta\|_2\leq2\epsilon$ and
$\langle\widetilde\beta,\beta\rangle>12b^2$.
For the finitely many coordinates used, \cite[Lemma~7.2]{WZ2026}
provides constituent test functionals supported on $I_i$ whose
values on $x_i$ approximate $\Psi(x_i)_\gamma$.
Their values on $z$ then approximate $u_i\Psi(x_i)_\gamma=\beta_\gamma$.
Approximate $\widetilde\beta$ from below by nonnegative rational
vectors. Their Euclidean norms are at most one and they are dominated
by $2c$, so they are admissible label-$h$ coefficient vectors.
All finitely many approximations occur in a common construction stage
of \cite[Definition~4.4]{WZ2026}; choosing them sufficiently accurately
gives an admissible group with $g_G(z)>8b^2$. Take $\kappa=8b^2$.
For a different label, the coefficient bounds and almost orthogonality
recorded above give
\[
 |g_{G'}(P_Iz)|
 \leq(2\sqrt2+12/32+1)2^{-\min(h,h')}
 <5\,2^{-\min(h,h')}.
\]
\end{proof}

\begin{lemma}\label{ca:interval-sums}
There is $C<\infty$, independent of $N\in D$, such that on every
tail of $B$ there are successive finite blocks $w_1,\ldots,w_N$ with
\[
 r_NS(a)\leq\left\|\sum_{j=1}^Na_jw_j\right\|
 \leq C\bigl(\sqrt N\|a\|_\infty+r_NS(a)\bigr),\qquad
 S(a)=\max_{1\leq k\leq l\leq N}\left|\sum_{j=k}^la_j\right|,
\]
for every real coefficient vector $a$.
\end{lemma}
\begin{proof}
We follow the chain construction in \cite[Lemma~9.1]{WZ2026}, using
Lemma~\ref{ca:self-group} at each step. Set $L_0=N$, choose $h_1\in H_N$,
and form $z_j,G_j$ of label $h_j$, on an interval $J_j$ beyond all
previous supports and with $\min J_j\geq L_{j-1}$.
Put $g_j=g_{G_j}$, $w_j=z_j/g_j(z_j)$ and $M=9/\kappa$.
Then $\|w_j\|\leq M$ and $g_j(w_j)=1$.
Choose $L_j>L_{j-1}$ so that
\[
 \left(\sum_{d\in D,\ d>L_j}\rho_d(w_j)^2\right)^{1/2}<1/N,
\]
and set $h_{j+1}=\sigma(N,G_1,\ldots,G_j)$ when $j<N$.
Any desired further coordinate gap may be imposed before choosing
$z_j$. Restricting this chain to the interval from $J_k$ through
$J_l$ gives $r_N|\sum_{j=k}^la_j|$, proving the lower bound.

For the upper bound suppose $\|a\|_\infty\leq1$, put
$w=\sum_ja_jw_j$, and write $w^A=\sum_{j\in A}a_jw_j$.
For $d\leq N$ set $I_+(d)=\{1,\ldots,N\}$; for $d>L_N$ set
$I_-(d)=\{1,\ldots,N\}$. If $L_{s-1}<d\leq L_s$, set
\[
 I_-(d)=\{1,\ldots,s-1\},\quad
 I_0(d)=\{s,s+1\}\cap\{1,\ldots,N\},\quad
 I_+(d)=\{s+2,\ldots,N\}.
\]
The unmentioned parts in the extreme cases are empty.
The tail estimates and the triangle inequality in $\ell_2(D)$ give
$\|(\rho_d(w^{I_-(d)}))_d\|_2\leq1$.
For the middle part, square the pointwise sum of at most two terms:
\[
 \sum_d\rho_d(w^{I_0(d)})^2
 \leq2\sum_{j=1}^N\sum_{d:\ j\in I_0(d)}\rho_d(w_j)^2
 \leq2NM^2.
\]
Here a fixed $j$ belongs to the two adjacent, disjoint ranges of $d$;
there is no additional multiplicity factor.

Fix $d$, write $w'=w^{I_+(d)}$, and test it against a $d$-chain
$(G'_t)$ restricted to $I$. If $t_0$ is the first group meeting
$\operatorname{supp}P_Iw'$, its weighted contribution is at most
$r_d\|w\|$, by the group bound and interval contractivity.
If there is no such group, the test is zero.
For $t>t_0$, the coding gives $h'_t\geq\max(d,N)$.
For $j\in I_+(d)$ we likewise have $h_j\geq\max(d,N)$:
when $d>N$, the preceding group begins beyond $L_{j-2}\geq L_s\geq d$.
This is the reason for retaining two indices in $I_0(d)$.
All pairs with different labels therefore contribute in total at most
\[
 E_{d,N}=5\kappa^{-1}N d^{3/4}2^{-\max(d,N)}.
\]
There is $C_0<\infty$ such that $\|(E_{d,N})_d\|_2\leq C_0$ for every
$N$, since $2\max(d,N)\geq d+N$ and
$\sup_{N\geq1}N^22^{-N}\sum_{d\in D}d^{3/2}2^{-d}<\infty$.

For equal labels, the coding uniqueness of \cite[Lemma~4.3]{WZ2026}
forces $d=N$ and $t=j$. All groups before the last matching label
coincide in the two chains. The last matching pair costs at most $M$
before weighting. Earlier matching indices with $t>t_0$ and
$j\in I_+(d)$ are consecutive. Of their intervals $J_j$, those
contained in $I$ contribute the signed sum of their $a_j$, whose
modulus is at most $S(a)$. At most two intervals are cut partially,
each contributing at most $M$; all other terms vanish.
Keeping this signed sum intact, and estimating the unequal-label
terms separately, gives
\[
 \rho_d(w')\leq r_d\|w\|+E_{d,N}
       +\mathbf1_{\{N\}}(d)r_N\bigl(S(a)+3M\bigr).
\]
Since disjoint supports give $\|w\|_2\leq M\sqrt N$, Minkowski's
inequality in the profile formula yields
\[
 (1-\|R\|_2)\|w\|
 \leq M\sqrt N+1+M\sqrt{2N}+C_0+r_N\bigl(S(a)+3M\bigr).
\]
Now $\|R\|_2\leq1/32$ and $r_N\leq1$ give the required bound with a
constant depending only on $M$; homogeneity treats arbitrary $a$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{ca:uniform-cubes}]
For a fixed $m$, choose $N\in D$ large enough that
$L=\lfloor N/(2m)\rfloor$ satisfies $r_NL\geq\sqrt N$.
For $t\in\mathbb R^m$, form $a(t)\in\mathbb R^N$ by putting $L$
consecutive copies of $t_1$, then $L$ copies of $-t_1$, then $L$
copies of $t_2$, then $L$ copies of $-t_2$, and so on, followed by
zeros. The partial sums return to zero after each pair and attain
$Lt_j$ during the $j$th pair. Consequently
\[
 L\|t\|_\infty\leq S(a(t))\leq2L\|t\|_\infty.
\]
Lemma~\ref{ca:interval-sums} shows that
$Ut=(r_NL)^{-1}\sum_ja_j(t)w_j$ has lower bound one and upper bound
$3C$. Its coordinate images are successive finite blocks, and the
construction can start after any prescribed index. Repeating it
after the preceding finite support proves the assertion about gaps.

For completeness, let $Y\subset\Xw$ be closed and infinite-dimensional.
Inductively choose unit vectors $y_i\in Y$ vanishing on the preceding
initial coordinate segment, and normalized successive finite blocks
$x_i$ such that $\sum_i\|y_i-x_i\|<1/2$.
This is possible because every finite-codimensional subspace of $Y$
is infinite-dimensional and the basis expansions converge.
On $B=[x_i]$, interval contractivity gives
$|a_i|\leq\|\sum_ja_jx_j\|$.
Thus the map $Sx_i=y_i$ extends with $\|S-I_B\|<1/2$, is bounded
below, and has closed range in $Y$. Transferring the constructed
cubes through $S$ proves the assertion for $Y$.
Finite coordinate support is claimed only for the cubes in block
subspaces, not for their images under this perturbation.

Finally, if $U$ is any of the real embeddings with bounds $1,K$, then
\[
 \|U_{\mathbb C}z\|
 =\sup_\theta\|U(\operatorname{Re}(e^{\mathrm i\theta}z))\|,
 \qquad
 \sup_\theta\|\operatorname{Re}(e^{\mathrm i\theta}z)\|_\infty
 =\|z\|_\infty.
\]
Hence $U_{\mathbb C}$ has the same lower and upper bounds, and it
preserves the stated finite-support and gap properties whenever $U$
has them.
\end{proof}

\section{The canonical copy of the compact-operator bidual}\label{ca:sec-bidual}

We give the duality argument used in the realization, specifying the
canonical embedding without an approximation hypothesis.
For a separable reflexive space $Z$ over $\F$, put
\[
 V_Z=Z\widehat\otimes_\pi Z^*,\qquad
 \langle T,z\otimes f\rangle=f(Tz).
\]
Projective tensor duality identifies $V_Z^*$ isometrically with
$\Lop(Z)$; see \cite{Ryan2002}.

\begin{lemma}\label{ca:bidual}
Let $Z$ be separable and reflexive. The restriction map
\[
 R_Z:V_Z\longrightarrow\Kop(Z)^*,\qquad
 R_Z(v)(K)=\langle K,v\rangle,
\]
maps the closed unit ball onto the closed unit ball. Its adjoint
is a canonical linear isometry
\[
 \Theta_Z=R_Z^*:\Kop(Z)^{**}\longrightarrow\Lop(Z)
\]
which extends the identity on $\Kop(Z)$. Its range is
\begin{equation}\label{ca:eq-bidual-range}
 \mathcal B_Z=(\ker R_Z)^\perp
     =\overline{\Kop(Z)}^{\,\sigma(\Lop(Z),V_Z)}.
\end{equation}
The space $\mathcal B_Z$ is a norm-closed two-sided ideal of
$\Lop(Z)$. On norm-bounded sets the topology
$\sigma(\Lop(Z),V_Z)$ agrees with the weak operator topology.
In particular, every bounded strong operator limit of compact
operators belongs to $\mathcal B_Z$.
\end{lemma}

\begin{proof}
The set $D=(B_Z,w)\times(B_{Z^*},w)$ is compact and metrizable.
For $K\in\Kop(Z)$ define $\widehat K(z,f)=f(Kz)$ on $D$.
A compact operator maps a weakly convergent net in $B_Z$ to
a norm-convergent net: every norm cluster point of the image
must be the image of the weak limit, and the image has compact
norm closure. Hence $\widehat K$ is continuous, and
$K\mapsto\widehat K$ is an isometry into $C(D,\F)$.

For $\ell\in\Kop(Z)^*$, Hahn--Banach and the Riesz representation
theorem give a finite real or complex measure $\mu$ on $D$ with
\[
 \ell(K)=\int_D f(Kz)\,d\mu(z,f),\qquad |\mu|(D)=\|\ell\|.
\]
Both $Z$ and $Z^*$ are norm separable. The identity maps from
their weak unit balls into the norm topologies are Borel
measurable: norm-open subsets are countable unions of relative
norm-closed balls, and those balls are weakly closed.
Thus $(z,f)\mapsto z\otimes f$ is strongly measurable with values
in the separable space $V_Z$ and is bounded by one. Its Bochner
integral $v$ satisfies $\|v\|_\pi\leq\|\ell\|$ and represents
$\ell$. Contractivity of $R_Z$ proves the unit-ball assertion.

The adjoint of a metric quotient is an isometry onto the
annihilator of its kernel. The pairing shows that the canonical
image of $K\in\Kop(Z)$ is mapped to $K$. The annihilator
identity gives \eqref{ca:eq-bidual-range}; Goldstine's theorem
also shows that the unit ball of $\mathcal B_Z$ is the weak-star
closure of the compact contractions.

For $A,B\in\Lop(Z)$, multiplication $T\mapsto ATB$ is weak-star
continuous with preadjoint $z\otimes f\mapsto Bz\otimes A^*f$.
It preserves $\Kop(Z)$ and hence $\mathcal B_Z$. Elementary
tensors test weak operator convergence, and their finite sums
are norm dense in $V_Z$. A uniform bound on the operator norms
therefore makes weak operator convergence equivalent to
convergence against all of $V_Z$.
\end{proof}

\begin{proposition}\label{ca:defect-classification}
Suppose $Z$ is separable and reflexive and $\Cal(Z)$ is finite
dimensional. Write $q_Z:\Lop(Z)\to\Cal(Z)$ for the quotient
and set $J_Z=q_Z(\mathcal B_Z)$. Then $J_Z$ is a two-sided ideal and
\begin{equation}\label{ca:eq-defect}
 \Kop(Z)^{**}/\Kop(Z)\simeq J_Z,
 \qquad
 \dim\bigl(\Lop(Z)^{**}/\Lop(Z)\bigr)=\dim J_Z.
\end{equation}
If $Z$ has a Schauder basis, then $J_Z=\Cal(Z)$.
\end{proposition}

\begin{proof}
The first isomorphism follows from Lemma~\ref{ca:bidual}:
the kernel of $q_Z|_{\mathcal B_Z}$ is $\Kop(Z)$.
As a Banach space $\Lop(Z)$ is the direct sum of $\Kop(Z)$
and a finite-dimensional complement. Passing to biduals
gives the equality of defects. If $P_n$ are the partial sum
projections of a Schauder basis, then $P_nT$ are uniformly
bounded finite-rank operators converging strongly to $T$.
Thus $\mathcal B_Z=\Lop(Z)$.
\end{proof}

\begin{corollary}\label{ca:scalar-trace}
Let $Z$ be separable, reflexive and infinite dimensional,
with $\Lop(Z)=\F I_Z+\Kop(Z)$. If $v\in V_Z$ satisfies
$\langle I_Z,v\rangle=1$ and $\langle K,v\rangle=0$ for
every $K\in\Kop(Z)$, then $\Kop(Z)$ and $\Lop(Z)$ are reflexive.
\end{corollary}

\begin{proof}
The tensor represents the scalar character $\chi(aI_Z+K)=a$.
Equation~\eqref{ca:eq-bidual-range} gives
$\mathcal B_Z\subseteq\ker\chi=\Kop(Z)$. The opposite
inclusion always holds. Apply Proposition~\ref{ca:defect-classification}.
\end{proof}

\section{Block tensors annihilating compact operators}\label{ca:sec-traces}

We construct explicit projective tensors separating the identity from
compact operators. The block formulas will allow several quotient
functionals to be prescribed simultaneously.
The method belongs to the classical trace approach to the
approximation problem developed by Enflo and Davie
\cite{Enflo1973,Davie1973}; see also the exposition of Figiel and
Pe\l czy\'nski \cite{FigielPelczynski1974}. We give the needed
block identities and estimates explicitly, including annihilation
of all compact operators.

\begin{lemma}\label{ca:signs}
Put $d_n=2^n$, $m_n=2^{4n}$ and $\eta_n=2^{-n/4}$.
For some $n_0$ there are sign matrices
$A_n=(a^n_{ji})\in\{-1,1\}^{m_n\times d_n}$ and
$B_n=(b^n_{ji})\in\{-1,1\}^{m_n\times d_{n-1}}$, $n\geq n_0$,
such that
\begin{align}
 A_n^{\mathsf T}A_n&=m_n I_{d_n},&
 B_n^{\mathsf T}B_n&=m_n I_{d_{n-1}},&
 A_n^{\mathsf T}B_n&=0; \label{ca:columns}\\
 \left|d_n^{-1}\sum_i a^n_{ji}a^n_{ki}\right|&\leq\eta_n
       &&(j\ne k), \label{ca:row-a}\\
 \left|d_{n-1}^{-1}\sum_i b^n_{ji}b^n_{ki}\right|&\leq\eta_n
       &&(j\ne k), \label{ca:row-b}\\
 \left|d_n^{-1}\sum_i a^n_{ji}b^{n+1}_{ki}\right|&\leq\eta_n
       &&(1\leq j\leq m_n,\ 1\leq k\leq m_{n+1}).
       \label{ca:adjacent-rows}
\end{align}
\end{lemma}
\begin{proof}
Index the rows at level $n$ by $\mathbb F_2^{4n}$. Independently
for each of the $d_n+d_{n-1}$ columns choose a uniform character
of this group and an independent sign, and use their product as
that column. Distinct selected characters give orthogonal columns;
a collision has probability at most $(d_n+d_{n-1})^2/(2m_n)$.
For distinct rows the products in their correlation are independent
unbiased signs as the column varies. For rows at adjacent levels
the independent column signs give the same conclusion.
For independent unbiased signs $\epsilon_i$, the estimate
$\cosh t\leq e^{t^2/2}$ gives
\[
 \mathbb P\left(\left|q^{-1}\sum_{i=1}^q\epsilon_i\right|>u\right)
       \leq2e^{-qu^2/2}.
\]
A union bound for all failures assigned to level $n$ is at most
\[
 \frac{(d_n+d_{n-1})^2}{2m_n}
 +2(2m_n^2+m_nm_{n+1})e^{-d_{n-1}\eta_n^2/2}.
\]
This is summable, since $d_{n-1}\eta_n^2/2=2^{n/2-2}$.
Choose $n_0$ so that its tail sum is less than one. With positive
probability there are no failures at any level $n\geq n_0$.
\end{proof}

\begin{lemma}\label{ca:trace-blocks}
Let $E$ be a reflexive space over $\F$ with a normalized bimonotone
Schauder basis $(e_k)$. Suppose successive finite intervals $I_n$
and maps $U_n:\ell_\infty^{m_n}(\F)\to P_{I_n}E$ satisfy
\[
 \|v\|_\infty\leq\|U_nv\|\leq C\|v\|_\infty\qquad(n\geq n_0).
\]
Let $\mathcal M$ consist of any basis indices outside all $I_n$.
There are vectors $z_{ni}$, functionals $h_{nj}\in E^*$ and
$f_{ni}\in V^*$, where
\[
 V=\overline{\operatorname{span}}
   \bigl(\{z_{ni}:n\geq n_0,\ 1\leq i\leq d_n\}
          \cup\{e_k:k\in\mathcal M\}\bigr),
\]
with the following properties:
\begin{gather}
 z_{ni}=U_n(a^n_{\cdot i})+U_{n+1}(b^{n+1}_{\cdot i}),\qquad
 \|z_{ni}\|\leq2C,\qquad \|P_{I_n}z_{ni}\|\geq1,
       \label{ca:z-blocks}\\
 \|h_{nj}\|\leq1,\qquad h_{nj}=h_{nj}P_{I_n},\qquad
 h_{nj}(U_nv)=v_j, \label{ca:h-coordinates}\\
 f_{ni}=\left.\frac1{m_n}\sum_{j=1}^{m_n}a^n_{ji}h_{nj}\right|_V
       =\left.\frac1{m_{n+1}}\sum_{j=1}^{m_{n+1}}
                      b^{n+1}_{ji}h_{n+1,j}\right|_V,
       \label{ca:f-two-formulas}\\
 f_{ni}(z_{qk})=\delta_{nq}\delta_{ik},\qquad
 f_{ni}(e_k)=0\ (k\in\mathcal M),\qquad \|f_{ni}\|\leq1.
       \label{ca:biorthogonal-trace}
\end{gather}
For $n>n_0$ set
\[
 w_{nj}=\frac1{d_n}\sum_{i=1}^{d_n}a^n_{ji}z_{ni}
       -\frac1{d_{n-1}}\sum_{i=1}^{d_{n-1}}b^n_{ji}z_{n-1,i}.
\]
Then $\|w_{nj}\|\leq5C\eta_n$ and, in
$V\widehat\otimes_\pi V^*$,
\begin{equation}\label{ca:telescoping-trace}
 t_n:=\frac1{d_n}\sum_{i=1}^{d_n}z_{ni}\otimes f_{ni},\qquad
 t_n-t_{n-1}=\frac1{m_n}\sum_{j=1}^{m_n}
                          w_{nj}\otimes h_{nj}|_V.
\end{equation}
Thus $t_n$ converges in projective norm to a tensor $t$ satisfying
\[
 \langle I_V,t\rangle=1,\qquad
 \langle K,t\rangle=0\quad(K\in\Kop(V)).
\]
The families $z_{ni}$ are weakly null uniformly in $i$ as $n\to\infty$.
\end{lemma}
\begin{proof}
Use Lemma~\ref{ca:signs} to define $z_{ni}$ as in
\eqref{ca:z-blocks}. Each coordinate functional of $U_n^{-1}$
on its range has norm at most one. Extend it to $P_{I_n}E$ by
Hahn--Banach and compose with $P_{I_n}$ to obtain $h_{nj}$.
By \eqref{ca:columns}, both expressions in
\eqref{ca:f-two-formulas} have the stated biorthogonal values
on $z_{qk}$. They vanish at every unused basis coordinate, and
therefore agree on $V$. Their norm is at most one.

In block $I_n$, the coefficient vector of $w_{nj}$ is the difference
of the normalized $j$th rows of $A_nA_n^{\mathsf T}$ and
$B_nB_n^{\mathsf T}$. Its $j$th entry is zero, and all other entries
have modulus at most $2\eta_n$. In blocks $I_{n-1}$ and $I_{n+1}$,
\eqref{ca:adjacent-rows} gives bounds $\eta_{n-1}$ and $\eta_n$,
respectively. Hence
\[
 \|w_{nj}\|\leq C(\eta_{n-1}+3\eta_n)<5C\eta_n.
\]
The first expression for $f_{ni}$ and the second for $f_{n-1,i}$
give \eqref{ca:telescoping-trace} exactly. Consequently
$\|t_n-t_{n-1}\|_\pi\leq5C\eta_n$, a summable bound, and the
projective limit exists. Biorthogonality gives
$\langle I_V,t_n\rangle=1$.

The basis of the reflexive space $E$ is shrinking. The vectors
$z_{ni}$ have uniformly bounded norms and supports tending to
infinity. Every functional on $E$ tends uniformly to zero on these
families. Extend a functional on $V$ by Hahn--Banach to obtain the
same conclusion in $V$. Compactness then gives
$\max_i\|Kz_{ni}\|\to0$ for $K\in\Kop(V)$. Therefore
\[
 |\langle K,t_n\rangle|
 \leq\frac1{d_n}\sum_i\|Kz_{ni}\|\|f_{ni}\|
 \leq\max_i\|Kz_{ni}\|\longrightarrow0.
\]
Continuity of the pairing proves the assertion about $t$.
\end{proof}

\begin{remark}\label{ca:cap-obstruction}
The tensor also directly obstructs compact approximation. The set
\[
 D_V=\{0\}\cup\{z_{n_0i}:1\leq i\leq d_{n_0}\}
       \cup\{2^{n/8}w_{nj}:n>n_0,\ 1\leq j\leq m_n\}
\]
is norm compact, since the norms in its last family tend uniformly
to zero. The telescoping representation implies
\[
 |\langle T,t\rangle|
 \leq\left(1+\sum_{n>n_0}2^{-n/8}\right)
            \sup_{x\in D_V}\|Tx\|\qquad(T\in\Lop(V)).
\]
Since $t(I_V-K)=1$ for every compact $K$, the identity cannot be
approximated uniformly on $D_V$ by compact operators. Thus $V$
fails the compact approximation property; no separate external
criterion for that failure is needed in the realization theorem.
\end{remark}

\section{Realization of finite-dimensional algebras}\label{ca:realization-section}

Let $A$ be a nonzero finite-dimensional unital Banach algebra over
$\F$, with $d=\dim A$ and $\|1_A\|=1$. The argument below uses
Theorem~\ref{ca:matrix}, a normalized shrinking basis of $E$, and,
for ideal prescription, the block tensors of
Lemma~\ref{ca:trace-blocks}.

\begin{theorem}\label{ca:with-basis}
There is an infinite-dimensional reflexive Banach space $Y$, with
a Schauder basis and isomorphic to a subspace of $E^{2d}$, such that
$\Cal(Y)$ is isometrically isomorphic to $A$ as a unital algebra.
The quotient map admits a unital multiplicative isometric section.
\end{theorem}
\begin{proof}
Put $F=A\oplus_\infty A$ and fix a basis $b_1,\ldots,b_d$ of $A$.
Consider
\[
 H_1=A\oplus0,\quad H_2=0\oplus A,\quad H_3=\{(x,x):x\in A\},
 \qquad H_{3+j}=\{(x,xb_j):x\in A\}.
\]
The maps preserving every $H_s$ are precisely
$M_a(x,y)=(ax,ay)$, $a\in A$.
Indeed, $H_1,H_2$ force block diagonality, $H_3$ identifies the
diagonal entries with one map $S$, and the remaining graphs give
$S(xb_j)=S(x)b_j$. This holds for all $b\in A$ by linearity.
Taking $x=1_A$ yields $S(b)=S(1_A)b$. The converse follows from
associativity. Submultiplicativity and evaluation at $(1_A,0)$ give
$\|M_a\|=\|a\|$.

Normalize the basis $(e_n)$ of $E$ and partition $\mathbb N$ into
infinite sets $N_1,\ldots,N_{d+3}$. Define
\[
 Y=\{u\in E\widehat\otimes_\varepsilon F:
      (e_n^*\otimes I_F)u\in H_s\text{ whenever }n\in N_s\}.
\]
It is a closed subspace of a finite power of the reflexive space
$E$. Initial basis projections tensored with $I_F$ preserve $Y$
and converge strongly to its identity. Their blocks are
$e_n\otimes H_s$. Concatenate a fixed basis of each of the finitely
many $H_s$ in coordinate order. Internal block projections have
uniformly bounded norms, and a partial-sum projection consists of
an initial block projection plus one internal projection. This gives
a Schauder basis of $Y$.

For $T\in\Lop(Y)$, Theorem~\ref{ca:matrix}, applied to the inclusion
of its range in the ambient finite power, gives
\[
 T=(I_E\otimes M)|_Y+K,\qquad M\in\Lop(F),\quad
 K\in\Kop(Y,E\widehat\otimes_\varepsilon F).
\]
Fix $h\in H_s$ and let $n\to\infty$ through $N_s$.
Since $e_n\otimes h$ is weakly null and $\sup_n\|e_n^*\|<\infty$,
\[
 H_s\ni(e_n^*\otimes I_F)T(e_n\otimes h)
       =Mh+(e_n^*\otimes I_F)K(e_n\otimes h)\longrightarrow Mh.
\]
Therefore $M$ preserves every $H_s$ and equals $M_a$.
Conversely, $U_a=(I_E\otimes M_a)|_Y$ preserves $Y$.
Now $T-U_a$ is compact with values in the closed subspace $Y$.
Thus $a\mapsto[U_a]$ is a surjective unital homomorphism onto
$\Cal(Y)$.

The injective tensor norm gives $\|U_a\|\leq\|a\|$.
For $n\in N_1$, the unit vectors $u_n=e_n\otimes(1_A,0)$ are
weakly null and satisfy $\|U_au_n\|=\|a\|$.
Every compact $L$ on $Y$ consequently satisfies
\[
 \|U_a-L\|\geq\lim_{n\in N_1}\|(U_a-L)u_n\|=\|a\|.
\]
Hence $\|[U_a]\|=\|U_a\|=\|a\|$, proving the isometry and
the asserted section.
\end{proof}

\section{Prescribing the image of the compact-operator bidual}
\label{ca:ideal-section}

For separable reflexive $Y$, let
$\Theta_Y:\Kop(Y)^{**}\to\Lop(Y)$ be the canonical embedding
from Lemma~\ref{ca:bidual}, and let $q_Y$ be the Calkin
quotient map. We prescribe the ideal
$q_Y\Theta_Y(\Kop(Y)^{**})$ together with the quotient algebra.

\begin{proof}[Proof of Theorem~\ref{ca:main}]
For $J=A$, use Theorem~\ref{ca:with-basis}.
Its uniformly bounded finite-rank basis projections $P_n$ satisfy
$P_nT\to T$ strongly for every $T\in\Lop(Y)$.
Lemma~\ref{ca:bidual} gives
$\Theta_Y(\Kop(Y)^{**})=\Lop(Y)$.
Assume henceforth $J\ne A$.

\emph{The finite-dimensional representation.}
Let $D_0=A/J$ have its quotient norm and write $\bar x=x+J$.
The identity $\bar1$ is nonzero and has norm one: it has norm at
most one, whereas a nonzero idempotent in a normed algebra has
norm at least one. Put $F=A\oplus_\infty A\oplus_\infty D_0$.
Use the first $d+3$ subspaces from the preceding proof with third
coordinate zero, and add
\[
 H_{d+4}=\{(x,0,\bar x):x\in A\},\qquad
 H_*=0\oplus0\oplus D_0.
\]
Their common invariant-subspace algebra consists of
\begin{equation}\label{ca:auxiliary-representation}
 M_a(x,y,v)=(ax,ay,\bar a v)\qquad(a\in A).
\end{equation}
Indeed, the first family determines the map on $A\oplus A$;
invariance of $H_*$ eliminates maps from the third coordinate to
the first two; and the graph $H_{d+4}$ determines the third-coordinate
map by surjectivity of $A\to D_0$. Conversely
\eqref{ca:auxiliary-representation} preserves every indicated
subspace. Its norm is $\|a\|$.

\emph{Free coordinates and exceptional blocks.}
Use the uniform finite cubes in $E$ and
Lemma~\ref{ca:trace-blocks} to obtain maps
$U_n:\ell_\infty^{m_n}\to E$, supported in successive intervals
$I_n$, with uniform lower and upper bounds $1,C$.
Leave at least $d+4$ unused basis indices between consecutive
intervals. Theorem~\ref{ca:uniform-cubes} provides finite supports arbitrarily far out with the same constants.
Partition the unused coordinates into infinite sets
$N_1,\ldots,N_{d+4}$.
Retain the vectors $z_{ni},w_{nj}$ and the two formulas for
$f_{ni}$ in Lemma~\ref{ca:trace-blocks}.
Extend the coordinate functionals of $U_n^{-1}$ to $P_{I_n}E$
by Hahn--Banach, and compose with $P_{I_n}$ to define $h_{nj}$
on all of $E$. Their norms are uniformly bounded and they vanish
at unused coordinates. On
\[
 V=\overline{\operatorname{span}}
 \bigl(\{z_{ni}:n\geq n_0,\ 1\leq i\leq d_n\}
       \cup\{e_k:k\in\textstyle\bigcup_sN_s\}\bigr),
\]
the two formulas for $f_{ni}$ still coincide: they agree on the
$z_{mj}$ and both vanish on all unused $e_k$.
In particular $\sup_{n,i}\|f_{ni}\|<\infty$.
Set
\begin{equation}\label{ca:constructed-Y}
 Y=\overline{\operatorname{span}}\left(
   \bigcup_{s=1}^{d+4}\bigcup_{k\in N_s}e_k\otimes H_s
     \ \cup\ \bigcup_{n,i}z_{ni}\otimes H_*\right)
       \subset E\widehat\otimes_\varepsilon F.
\end{equation}
This is reflexive and infinite-dimensional.
The $z_{ni}$ are uniformly bounded and weakly null as $n\to\infty$,
uniformly in $i$, because they are supported in tails of a shrinking
basis.

\emph{The Calkin algebra.}
For $T\in\Lop(Y)$, Theorem~\ref{ca:matrix} gives
$T=(I_E\otimes M)|_Y+K$, where $K$ is compact into the ambient
space. Testing at $e_k\otimes h$, $k\in N_s$, proves that
$M$ preserves every $H_s$ just as before.
To treat $H_*$, let $P:F\to A\oplus A$ be the first-two-coordinate
map. For $h\in H_*$, apply $P_{I_n}\otimes P$ to the identity
at $z_{n1}\otimes h$. This map annihilates $Y$: free coordinates
lie outside $I_n$, and exceptional vectors have their $F$-coordinate
in $H_*$. Thus
\[
 (P_{I_n}z_{n1})\otimes PMh
   =-(P_{I_n}\otimes P)K(z_{n1}\otimes h)\longrightarrow0.
\]
The compact term converges to zero by weak nullity and boundedness
of the projections. Since $\|P_{I_n}z_{n1}\|\geq1$, the crossnorm
identity forces $PMh=0$. Hence $M$ preserves $H_*$ as well and
equals $M_a$.
Conversely $L_a=(I_E\otimes M_a)|_Y$ preserves all generators of
\eqref{ca:constructed-Y}.
Thus $T=L_a+K$ with $K\in\Kop(Y)$.
The unit weakly null vectors $e_k\otimes(1_A,0,0)$, $k\in N_1$,
give $\|q_Y(L_a)\|=\|L_a\|=\|a\|$, as above.
This identifies $\Cal(Y)$ with $A$ isometrically.

\emph{The ideal in the quotient.}
If $a\in J$, then $\bar a=0$ and $L_a$ annihilates all exceptional
generators. Consequently
$((P_{[1,m]}\otimes I_F)L_a)|_Y$ has finite rank and takes values
in $Y$: its image consists of finitely many free subspaces
$e_k\otimes H_s$. These maps are uniformly bounded and converge
strongly to $L_a$. Lemma~\ref{ca:bidual} proves
$J\subset q_Y\Theta_Y(\Kop(Y)^{**})$.

Fix $\phi\in D_0^*$ and define
\[
 S_\phi=I_E\otimes[(x,y,v)\mapsto\phi(v)]:Y\to V,\qquad
 h=(0,0,\bar1).
\]
The range inclusion follows directly from \eqref{ca:constructed-Y}.
In $Y\widehat\otimes_\pi Y^*$ put
\[
 t_{\phi,n}=\frac1{d_n}\sum_{i=1}^{d_n}
       (z_{ni}\otimes h)\otimes(f_{ni}\circ S_\phi).
\]
The two representations of $f_{ni}$ give the algebraic identity
\[
 t_{\phi,n}-t_{\phi,n-1}
  =\frac1{m_n}\sum_{j=1}^{m_n}
       (w_{nj}\otimes h)\otimes(h_{nj}\circ S_\phi).
\]
Its projective norm is at most $C'\|\phi\|2^{-n/4}$ by
Lemma~\ref{ca:trace-blocks}. Hence $t_{\phi,n}\to t_\phi$ in
projective norm. Compact operators send the bounded families
$z_{ni}\otimes h$ uniformly to zero, so $t_\phi$ annihilates
$\Kop(Y)$. On the other hand, biorthogonality gives
\[
 \langle L_a,t_{\phi,n}\rangle=\phi(\bar a)\qquad\hbox{for every }n.
\]
The tensor $t_\phi$ therefore represents the functional
$L_a+K\mapsto\phi(\bar a)$ on $\Lop(Y)$.
By Lemma~\ref{ca:bidual}, a tensor annihilating $\Kop(Y)$
also annihilates $\Theta_Y(\Kop(Y)^{**})$.
Since $\phi$ is arbitrary, the reverse ideal inclusion follows.

The restriction of $q_Y$ to $\Theta_Y(\Kop(Y)^{**})$ has
kernel $\Kop(Y)$ and image $J$. This gives bidual codimension
$\dim J$ for $\Kop(Y)$.
Finally, the continuous section gives
$\Lop(Y)\simeq\Kop(Y)\oplus A$ as Banach spaces.
Taking biduals, with $A$ finite-dimensional, gives the same
codimension for $\Lop(Y)$.
\end{proof}

\begin{corollary}\label{ca:reflexive-all}
Every nonzero finite-dimensional unital Banach algebra $A$ with
$\|1_A\|=1$ is the isometric Calkin algebra of an
infinite-dimensional reflexive space $Y$ for which $\Lop(Y)$ is
reflexive. The quotient has a unital multiplicative isometric section.
\end{corollary}
\begin{proof}
Take $J=0$ in Theorem~\ref{ca:prescribed-ideal}.
\end{proof}

\begin{corollary}\label{ca:orders}
For each integer $m\geq0$ and either scalar field, there is an
infinite-dimensional reflexive space $Y$ such that both $\Kop(Y)$
and $\Lop(Y)$ are quasi-reflexive of order $m$.
Over $\mathbb C$, $Y$ can be chosen so that every bounded operator
on $Y$ has a one-point essential spectrum.
\end{corollary}
\begin{proof}
Use $A=\F[t]/(t^{m+1})$ with its coefficient $\ell_1$ norm and
$J=tA$; for $m=0$ this ideal is zero. The norm is submultiplicative,
$\|1_A\|=1$ and $\dim J=m$.
Every element is a scalar plus a nilpotent element. Its complex
spectrum consists of its constant coefficient.
Apply Theorem~\ref{ca:prescribed-ideal}, and use that the essential
spectrum is the spectrum of the Calkin class.
\end{proof}

Taking $A=M_n(\F)$ with its operator norm gives noncommutative
examples, and upper triangular matrix algebras give examples with
nonzero radical. For $r\geq2$ and $A=\F[t]/(t^r)$, the class of $t$ has exact
nilpotency order $r$ and its selected lift has the same order,
because the section is multiplicative and injective.

\end{document}